\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The majority relation of Fishburn's alternating scheme: proof of a conjecture of Reiner and Tenner}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}

\newcommand{\codd}{c_{\mathrm{odd}}}
\newcommand{\ceven}{c_{\mathrm{even}}}
\newcommand{\file}[1]{\texttt{#1}}

\title[The majority relation of Fishburn's alternating scheme]{The majority relation of Fishburn's alternating scheme: proof of a conjecture of Reiner and Tenner}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
A Condorcet domain is a set of rankings of candidates for which majority voting produces no cycles if all voters
choose their rankings from the set. Reiner and Tenner asked for the majority relation when every ranking in the
domain gets one vote. For the domains that belong to the words $(c_{\mathrm{odd}}c_{\mathrm{even}})^p$ with $p\le n/2$,
where $c_{\mathrm{odd}}$ and $c_{\mathrm{even}}$ are the products of the adjacent transpositions in $S_n$ with odd and
with even index, they conjectured in 2025 that there are no ties and that the majority relation is the ranking given by
the first half of the word. The case $p=n/2$ is Fishburn's alternating scheme for even $n$. We prove the conjecture for
all $n\ge3$. For $n=2$ there is a tie. In the alternating scheme for even $n\ge4$ the majority puts all even candidates
before all odd ones. The heap of the word, a poset, becomes symmetric if elements are added at the top, and also if
elements are added at the bottom. The symmetry gives ties, and the Harris-Kleitman inequality shows how a tie is broken
when the added elements are removed again. We also find a formula for the whole tally. It counts walks on a path with
$2p+2$ vertices and leads to a second proof, which is elementary.
\end{abstract}

\maketitle

\section{Introduction}

\subsection*{Voting and Condorcet domains}

Every voter ranks the candidates $1,2,\dots,n$. We write a ranking as a word $w_1w_2\cdots w_n$ with the first choice
first. The \emph{majority relation} compares two candidates at a time: $a\prec b$ means that more than half of the voters
put $a$ before $b$. If exactly half of them do so, there is a \emph{tie} between $a$ and $b$. The majority relation can
have cycles. If three voters have the rankings $123$, $231$ and $312$, then $1\prec2\prec3\prec1$, each time with two
votes against one. This is Condorcet's paradox.

A \emph{Condorcet domain} is a set of rankings without the pattern behind the paradox: there are no three candidates
$a,b,c$ that stand in the order $abc$ in one ranking of the set, in the order $bca$ in a second one, and in the order
$cab$ in a third one. If all votes come from such a set, then the majority relation has no cycles, no matter how many
voters choose each of the rankings \cite{PS}. Fishburn \cite{Fishburn} found large Condorcet domains with a simple rule.
His \emph{alternating scheme} consists of all rankings of $1,\dots,n$ such that for all $i<j<k$ the candidate $j$ is not
the last of the three if $j$ is even, and not the first of the three if $j$ is odd. (If one exchanges first and last in
this rule, all rankings are read backwards.) For $n\le7$ no Condorcet domain is larger \cite{AE}. For $n=4$ the
alternating scheme consists of the nine rankings
\begin{equation}\label{eq:nine}
  1234,\ 2134,\ 1243,\ 2143,\ 2413,\ 4213,\ 2431,\ 4231,\ 4321 .
\end{equation}
Suppose that each of them gets one vote. Then $2$ wins against $1$ by $7$ votes to $2$, against $3$ by $8$ to $1$, and against $4$ by
$6$ to $3$. Candidate $4$ wins against $1$ by $5$ to $4$ and against $3$ by $7$ to $2$, and $1$ wins against $3$ by $6$ to $3$. So there
are no ties, and the majority relation is itself a ranking, namely $2413$. Which ranking is it for larger $n$?

\subsection*{The conjecture}

Reiner and Tenner \cite{RT} studied this question for Condorcet domains of tiling type \cite{DKK}. Such a domain is
described by a word. For $1\le k\le n-1$ let the letter $s_k$ stand for the exchange of the entries in the positions $k$
and $k+1$ of a ranking. We read a word in these letters from left to right and apply it to the ranking $12\cdots n$. If
$|j-k|\ge2$ and the letters $s_j$ and $s_k$ are neighbors in a word, then they can change places, and the result remains the
same. All words that arise from a given word by such changes form its \emph{commutation class}. The domain of the word
consists of all rankings that we get if we read the first letters, possibly none or all, of a word in the commutation
class.

Let $\codd=s_1s_3s_5\cdots$ and $\ceven=s_2s_4s_6\cdots$ be the products of all letters with odd and with even index. We
consider the word
\begin{equation}\label{eq:word}
  (\codd\ceven)^p=\codd\,\ceven\,\codd\,\ceven\,\cdots\,\codd\,\ceven\qquad(2p\text{ factors}),\qquad1\le p\le n/2,
\end{equation}
and denote its domain by $D_{n,p}$. The condition $p\le n/2$ makes sure that the word is reduced, which means that no two
candidates are exchanged twice, and then $D_{n,p}$ is a Condorcet domain \cite[Sections 1 and 4.3]{RT}. If $n$ is even
and $p=n/2$, it is the alternating scheme \cite{GR}, \cite[Section 4.3]{RT}. For example, the word for $n=4$ and $p=2$ is
$s_1s_3s_2s_1s_3s_2$. If we read it letter by letter, we get $1234$, $2134$, $2143$, $2413$, $4213$, $4231$, $4321$. The
other two rankings in \eqref{eq:nine} come from the word $s_3s_1s_2s_3s_1s_2$ in its commutation class.

\begin{conjecture}[Reiner and Tenner {\cite[Conjecture 4.5]{RT}}]\label{conj}
Let $1\le p\le n/2$, and let every ranking in $D_{n,p}$ have one vote. Then the majority relation is the ranking $u$ that
is given by the first $p$ of the $2p$ factors in \eqref{eq:word}: we have $a\prec b$ if and only if $a$ stands before $b$ in
$u$.
\end{conjecture}

In particular, there should be no ties. In the example $u$ is given by $\codd\ceven=s_1s_3s_2$, so $u=2413$. The conjecture
was based on experiments. For the words $(\codd\ceven)^p\codd$ with an odd number of factors, which include the
alternating scheme for odd $n$, Reiner and Tenner determined the majority relation \cite[Proposition 4.4]{RT}. There the
pairs that are exchanged by the factor in the middle are ties. The proof uses that such a word remains the same if it is
read backwards. A word that begins with $\codd$ and ends with $\ceven$ does not have this symmetry. Reiner and Tenner
suspected that one could settle the conjecture by computing the whole tally. We have not found a proof in the literature.

\subsection*{Results}

\begin{theorem}\label{thm:main}
Conjecture~\ref{conj} is true for all $n\ge3$ and all $p$ with $1\le p\le n/2$.
\end{theorem}

For $n=2$ and $p=1$, a case that is not excluded in \cite{RT}, the domain is $\{12,21\}$, and there is a tie between the two
candidates. This is the only exception.

\begin{corollary}\label{cor:scheme}
Let $n\ge4$ be even, and let every ranking in the alternating scheme have one vote. Then the majority relation is the ranking in
which all even candidates $j$ come first, by increasing distance $\bigl|j-\frac{n+1}2\bigr|$ from the middle, and then all odd ones, by
decreasing distance from the middle.
\end{corollary}

For example, the majority relation is $426153$ for $n=6$ and $46281735$ for $n=8$.

The proof of Theorem~\ref{thm:main} in Section~\ref{sec:proof} works with the order ideals of a partially ordered set, the heap of the
word, which we recall from \cite{RT} in Section~\ref{sec:heap}. Section~\ref{sec:tally} contains the whole tally and a second, elementary
proof, and Section~\ref{sec:other} is about other heaps.

\section{The heap of the word}\label{sec:heap}

Let $n\ge3$ and $1\le p\le n/2$. We number the factors in \eqref{eq:word} from $0$ to $2p-1$ and write $(k,t)$ for the letter
$s_k$ in the factor with the number $t$. We call $t$ the \emph{height} of this letter. The factors with even numbers are $\codd$, so
the letters form the set $P$ of all pairs $(k,t)$ with $1\le k\le n-1$ and $0\le t\le2p-1$ for which $k+t$ is odd. Let
\begin{equation}\label{eq:order}
  (k,t)\le(k',t')\quad\text{if and only if}\quad|k-k'|\le t'-t .
\end{equation}
This is a partial order on $P$. It is generated by the relations $(k,t)<(k+1,t+1)$ and $(k,t)<(k-1,t+1)$. For if
$|k-k'|\le t'-t$, then these two numbers have the same parity, and one can go from $k$ to $k'$ in $t'-t$ steps of length $1$
without leaving the set $\{1,\dots,n-1\}$, because this set has at least two elements. Two letters $(k,t)$ and $(k',t')$ with
$|k-k'|\le1$ and $t<t'$ can never change places, so $(k,t)$ always stands before $(k',t')$. These relations generate the same
partial order \eqref{eq:order}. In other words, $P$ is the \emph{heap} of the word \cite[Section 1]{RT}.

An \emph{order ideal} of a finite partially ordered set (poset) is a subset, possibly empty, that contains with every
element all smaller ones. We need the following facts \cite[Propositions 2.1 and 2.3]{RT}. If we read the first letters of a
word in the commutation class, then these letters form an order ideal of $P$, and the ranking that we get depends only on
this order ideal. In this way the rankings in $D_{n,p}$ correspond one to one to the order ideals of $P$. Every letter
$(k,t)$ exchanges two candidates $a<b$ that stand in the order $ab$ before. They are the same two candidates in all words of
the commutation class, and we say that $(k,t)$ \emph{belongs} to the pair $a,b$. In a ranking in $D_{n,p}$ the candidate $b$
stands before $a$ if and only if a letter in the corresponding order ideal belongs to the pair $a,b$.

The ranking $u$ in Conjecture~\ref{conj} corresponds to the order ideal of all letters of height at most $p-1$. So
Theorem~\ref{thm:main} is the case $p\le n/2$ of the following statement, in which $P$ is defined as above for all $n\ge3$ and
$p\ge1$. Figure~\ref{fig:heaps} shows two examples.

\begin{proposition}\label{prop:heap}
Let $n\ge3$ and $p\ge1$. Every element of $P$ of height at most $p-1$ lies in more than half of the order ideals of $P$, and
every element of height at least $p$ lies in less than half of them.
\end{proposition}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.7,v/.style={circle,fill,inner sep=1.5pt},w/.style={circle,draw,fill=white,inner sep=1.5pt}]
  \node (a) at (0,0) {$12$};
  \node (b) at (2,0) {$34$};
  \node (c) at (1,1) {$14$};
  \node (d) at (0,2) {$24$};
  \node (e) at (2,2) {$13$};
  \node (f) at (1,3) {$23$};
  \draw (a)--(c);
  \draw (b)--(c);
  \draw (c)--(d);
  \draw (c)--(e);
  \draw (d)--(f);
  \draw (e)--(f);
  \node at (-0.7,0) {\scriptsize(7)};
  \node at (2.7,0) {\scriptsize(7)};
  \node at (1.7,1) {\scriptsize(5)};
  \node at (-0.7,2) {\scriptsize(3)};
  \node at (2.7,2) {\scriptsize(3)};
  \node at (1.7,3) {\scriptsize(1)};
  \begin{scope}[xshift=6.2cm]
  \draw[dashed] (-0.6,1)--(4.6,1);
  \draw[dashed] (-0.6,2)--(4.6,2);
  \node[right] at (4.7,1) {height $p-1$};
  \node[right] at (4.7,2) {height $p$};
  \draw (0,0)--(1,1)--(0,2)--(1,3);
  \draw (2,0)--(1,1)--(2,2)--(1,3);
  \draw (2,0)--(3,1)--(2,2)--(3,3);
  \draw (4,0)--(3,1)--(4,2)--(3,3);
  \draw[dotted] (0,0)--(1,-1)--(2,0)--(3,-1)--(4,0);
  \draw[dotted] (0,4)--(1,3)--(2,4)--(3,3)--(4,4);
  \foreach \x/\y in {0/0,2/0,4/0,1/1,3/1,0/2,2/2,4/2,1/3,3/3} {\node[v] at (\x,\y) {};}
  \foreach \x/\y in {1/-1,3/-1,0/4,2/4,4/4} {\node[w] at (\x,\y) {};}
  \end{scope}
\end{tikzpicture}
\caption{Left: the heap for $n=4$ and $p=2$. Every element is given by its pair $a,b$, and the number in parentheses says how many
of the nine order ideals contain it. Right: the heap for $n=6$ and $p=2$ (black). With the upper white row it is symmetric about
the height $p$, with the lower one about the height $p-1$.}
\label{fig:heaps}
\end{figure}

\begin{proof}[Proof of Corollary~\ref{cor:scheme} from Theorem~\ref{thm:main}]
The first factor exchanges the entries in the positions $1,2$ and $3,4$ and so on up to $n-1,n$, the second one those in $2,3$ and
$4,5$ and so on up to $n-2,n-1$, and then this repeats. So an even candidate $j$ moves one position to the left with every factor until
it reaches the position $1$ after $j-1$ factors. It stays there for one factor and then moves one position to the right with every
factor. After $p=n/2$ factors it is at the position $j-p$ if $j>p$, and at the position $p-j+1$ if $j\le p$. In both cases this is
$\bigl|j-\frac{n+1}2\bigr|+\frac12\le p$. If we replace every candidate $j$ by $n+1-j$ and every position $i$ by $n+1-i$, then the ranking
$12\cdots n$ and all factors remain the same, because $n$ is even. So an odd candidate $j$ is at the position
$n+\frac12-\bigl|j-\frac{n+1}2\bigr|>p$.
\end{proof}

\section{Proof of the theorem}\label{sec:proof}

For a finite poset $Q$ and $x\in Q$ let the \emph{share} $\pi_Q(x)$ be the number of order ideals of $Q$ that contain $x$,
divided by the number of all order ideals of $Q$. If $x\le y$, then every order ideal that contains $y$ contains $x$, and
therefore $\pi_Q(y)\le\pi_Q(x)$. The first lemma is a special case of \cite[Lemma 3.3]{RT}.

\begin{lemma}\label{lem:tie}
Let $r$ be a map from a finite poset $Q$ onto itself that reverses the order: $x\le y$ if and only if $r(y)\le r(x)$. If
$r(x)=x$, then $\pi_Q(x)=\frac12$.
\end{lemma}

\begin{proof}
For an order ideal $I$ the set $r(I)$ contains with every element all larger ones. So $I'=Q\setminus r(I)$ is an order ideal.
The map $I\mapsto I'$ is injective, so it is a permutation of the set of all order ideals. Since $r(x)=x$, the order ideal $I'$
contains $x$ if and only if $I$ does not contain $x$.
\end{proof}

\begin{lemma}\label{lem:direction}
Let $x$ and $z$ be two different elements of a finite poset $Q$.
\begin{enumerate}
\item[(a)] If $z$ is a maximal element of $Q$, then $\pi_Q(x)\ge\pi_{Q\setminus\{z\}}(x)$, with strict inequality if $x<z$.
\item[(b)] If $z$ is a minimal element of $Q$, then $\pi_Q(x)\le\pi_{Q\setminus\{z\}}(x)$, with strict inequality if $z<x$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $L$ be the set of all order ideals of $Q\setminus\{z\}$, and let $B$ be the set of all elements below $z$. The order
ideals of $Q$ are the sets $I\in L$ and the sets $I\cup\{z\}$ with $I\in L$ and $B\subseteq I$. Let $N_x$, $N_B$ and $N_{xB}$
be the numbers of those $I\in L$ that contain $x$, that contain $B$, and that contain both. Then
\[
  \pi_Q(x)=\frac{N_x+N_{xB}}{|L|+N_B},\qquad\pi_{Q\setminus\{z\}}(x)=\frac{N_x}{|L|}.
\]
With any two sets, $L$ contains their union and their intersection. So $L$ is a distributive lattice. If a set in $L$ contains
$x$, or if it contains $B$, then so do all larger sets in $L$. The inequality of Harris \cite{Harris} and Kleitman
\cite{Kleitman}, in the form of Fortuin, Kasteleyn and Ginibre \cite{FKG} for finite distributive lattices, says that two such
properties are positively correlated:
\begin{equation}\label{eq:HK}
  |L|\,N_{xB}\ge N_x\,N_B .
\end{equation}
Hence $|L|(N_x+N_{xB})\ge N_x(|L|+N_B)$, and this is the claim. If $x<z$, then $x\in B$, so $N_{xB}=N_B$. Moreover $N_B>0$,
because $Q\setminus\{z\}$ itself is in $L$, and $N_x<|L|$, because the empty set is in $L$. So in this case \eqref{eq:HK} is
strict, and so is the claim.

(b) The complements of the order ideals of $Q$ are the order ideals of the poset $Q^*$ with the reversed order. So
$\pi_{Q^*}(x)=1-\pi_Q(x)$, and the same holds for $Q\setminus\{z\}$. Since $z$ is maximal in $Q^*$, the claim follows from (a).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:heap}]
For integers $a\le b$ let $Z[a,b]$ be the poset of all pairs $(k,t)$ with $1\le k\le n-1$, $a\le t\le b$ and $k+t$ odd, with the
order \eqref{eq:order}. So $P=Z[0,2p-1]$. Since $n\ge3$, for every $k$ in $\{1,\dots,n-1\}$ at least one of the numbers $k-1$
and $k+1$ is in this set, too.

\emph{Height at least $p$.} First let $x=(k,p)\in P$. The map $(l,t)\mapsto(l,2p-t)$ reverses the order of $Z[0,2p]$ and fixes
$x$. So $x$ has the share $\frac12$ in $Z[0,2p]$ by Lemma~\ref{lem:tie}. We get $P$ from $Z[0,2p]$ if we remove the elements of
height $2p$ one after the other. All of them are maximal, so by Lemma~\ref{lem:direction}(a) the share of $x$ never grows, and it
becomes smaller when an element larger than $x$ is removed. There is such an element, namely $(k,2p)$ if $p$ is even, and
$(k-1,2p)$ or $(k+1,2p)$ if $p$ is odd. Hence $\pi_P(x)<\frac12$. Now let $y=(l,t)\in P$ with $t>p$. There is an $x=(k,p)\in P$
with $x<y$: we can take $k=l$ if $t-p$ is even, and $k=l-1$ or $k=l+1$ if $t-p$ is odd. So $\pi_P(y)\le\pi_P(x)<\frac12$.

\emph{Height at most $p-1$.} First let $x=(k,p-1)\in P$. The map $(l,t)\mapsto(l,2p-2-t)$ reverses the order of $Z[-1,2p-1]$ and
fixes $x$, so $x$ has the share $\frac12$ in $Z[-1,2p-1]$. We get $P$ if we remove the elements of height $-1$, which are minimal, one
after the other. By Lemma~\ref{lem:direction}(b) the share of $x$ never becomes smaller, and it grows when an element smaller than $x$
is removed. There is such an element, namely $(k,-1)$ if $p$ is even, and $(k-1,-1)$ or $(k+1,-1)$ if $p$ is odd. Hence
$\pi_P(x)>\frac12$. For $y=(l,t)\in P$ with $t<p-1$ there is again an $x=(k,p-1)\in P$ with $y<x$, and
$\pi_P(y)\ge\pi_P(x)>\frac12$.
\end{proof}

This proves Theorem~\ref{thm:main}.

\section{The whole tally}\label{sec:tally}

Let $n\ge3$ and $p\ge1$. We consider walks on the path with the vertices $0,1,\dots,2p+1$, in which $h$ and $h+1$ are neighbors.
Let $W(m,h)$ be the number of walks with $m$ steps that start at $h$. So $W(0,h)=1$ and
\begin{equation}\label{eq:walks}
  W(m+1,h)=W(m,h-1)+W(m,h+1),\qquad\text{where}\quad W(m,-1)=W(m,2p+2)=0.
\end{equation}

\begin{theorem}\label{thm:tally}
Let $n\ge3$ and $1\le p\le n/2$. The number of rankings in $D_{n,p}$ is $\frac12\sum_{h=0}^{2p+1}W(n-2,h)$. Let $(k,t)\in P$. Read
the first $t$ factors in \eqref{eq:word}, and let $a$ and $b$ be the candidates that are then in the positions $k$ and $k+1$.
Then $a<b$, and the number of rankings in $D_{n,p}$ in which $b$ stands before $a$ is
\begin{equation}\label{eq:tally}
  \sum_hW(k-1,h)\,W(n-1-k,h),
\end{equation}
where $h$ runs through the numbers $t+2,t+4,t+6,\dots$ that are at most $2p+1$. All other pairs $a<b$ stand in the order $ab$ in
all rankings in $D_{n,p}$.
\end{theorem}

\begin{proof}
We count the order ideals of $P$ for any $p\ge1$. Let $I$ be an order ideal. For $1\le k\le n-1$ let $H(k)$ be the smallest number
$h\ge0$ such that $k+h$ is odd and $(k,h)\notin I$. Since $(k,t-2)<(k,t)$, an element $(k,t)$ of $P$ lies in $I$ if and only if
$t<H(k)$. So $I$ is determined by the function $H$. We have $0\le H(k)\le2p+1$, and $k+H(k)$ is odd.

Conversely, let $H$ be any function on $\{1,\dots,n-1\}$ with these two properties, and let $I$ be the set of all $(k,t)\in P$ with
$t<H(k)$. Since \eqref{eq:order} is generated by the relations between elements whose first numbers and whose heights differ by $1$,
the set $I$ is an order ideal if and only if $(l,t-1)\in I$ for all $(k,t)\in I$ with $t\ge1$ and all $l\in\{k-1,k+1\}$ with
$1\le l\le n-1$. For given $k$ the largest height in $I$ is $H(k)-2$, so this means that $H(k)-3<H(l)$ if $H(k)\ge3$. Since $H(k)$ and
$H(l)$ have different parities, this is the same as $H(l)\ge H(k)-1$. If $H(k)\le2$, then there is no condition, and
$H(l)\ge H(k)-1$ is true because of the parities. So $I$ is an order ideal if and only if $|H(k)-H(k+1)|=1$ for $1\le k\le n-2$.

Thus the order ideals of $P$ correspond one to one to the walks $H(1),H(2),\dots,H(n-1)$ with $n-2$ steps that start at an even
vertex $H(1)$. The reflection $h\mapsto2p+1-h$ exchanges even and odd vertices, so these are half of all walks with $n-2$ steps. This
gives the number of order ideals.

The element $(k,t)$ lies in $I$ if and only if $H(k)>t$. Let $h>t$ be a vertex such that $h-t$ is even. A walk with $H(k)=h$
consists of a walk with $k-1$ steps from $h$ to $H(1)$, read backwards, and a walk with $n-1-k$ steps from $h$ to $H(n-1)$. Since
$k+h$ is odd, $H(1)$ is even. So there are $W(k-1,h)W(n-1-k,h)$ such walks, and \eqref{eq:tally} is the number of order ideals that
contain $(k,t)$. By Section~\ref{sec:heap} this is the number of rankings with $b$ before $a$ for the pair $a<b$ that belongs to
$(k,t)$. This is the pair in the theorem, because the other letters in the factor of $(k,t)$ do not touch the positions $k$ and $k+1$.
\end{proof}

For $n=4$ and $p=2$ the numbers $W(1,h)$ are $1,2,2,2,2,1$, and the numbers $W(2,h)$ are $2,3,4,4,3,2$ with the sum $18$. This gives
$9$ rankings. The letter $(2,1)$ belongs to the pair $1,4$, and $4$ stands before $1$ in $W(1,3)^2+W(1,5)^2=5$ of them, as in the
introduction. For even $n$ and $p=n/2$ Galambos and Reiner \cite{GR} proved that there are
$2^{n-3}(n+3)-\frac{2n-3}2\binom{n-2}{n/2-1}$ rankings. Labb\'e and Lange \cite[Sections 2.3 and 2.4]{LL} gave another proof of this
formula by counting paths. Our walks are another form of these paths.

\subsection*{A second proof}

This proof of Proposition~\ref{prop:heap} uses only the walks. We need three properties of the numbers $W(m,h)$: (a) $W(m,h)=W(m,2p+1-h)$ for $0\le h\le2p+1$, (b)
$W(m,h-1)\le W(m,h)$ for $1\le h\le p$, and (c) $W(m,0)<W(m,1)$ if $m\ge1$. Part (a) follows from the reflection $h\mapsto2p+1-h$. For
$m=0$ part (b) is clear. Suppose that (b) is true for some $m$, and let $1\le h\le p$. By \eqref{eq:walks} we have
\[
  W(m+1,h)-W(m+1,h-1)=\bigl(W(m,h-1)-W(m,h-2)\bigr)+\bigl(W(m,h+1)-W(m,h)\bigr).
\]
The first difference on the right side is nonnegative by (b), and for $h=1$ it is $W(m,0)>0$. The second one is nonnegative by
(b) if $h<p$, and it is $0$ by (a) if $h=p$. This proves (b) and (c) for $m+1$.

Now fix $k$ with $1\le k\le n-1$, and let $f(h)=W(k-1,h)\,W(n-1-k,h)$. All these numbers are positive. By (a) and (b) we have
$f(h)\ge f(h')$ whenever $h$ is at most as far from the middle $p+\frac12$ as $h'$. By (c) we have $f(0)<f(1)$, because $n\ge3$ and
so the numbers $k-1$ and $n-1-k$ are not both $0$. We claim that for $p\le t\le2p-1$
\begin{equation}\label{eq:claim}
  \sum_{h>t}f(h)<\sum_{h\le t}f(h),
\end{equation}
where both sums run only over vertices $h$ for which $h-t$ is even. On the left side we have $h=t+2+2i$ with $i\ge0$ and
$2i\le2p-1-t$. We compare $f(t+2+2i)$ with $f(t-2i)$. Here $t-2i\ge2t-2p+1\ge1$, so the second number occurs on the right side. The
distance of $t+2+2i$ from $p+\frac12$ is $t-p+2i+\frac32$, and the distance of $t-2i$ from $p+\frac12$ is at most
$t-p+2i+\frac12$. So $f(t+2+2i)\le f(t-2i)$, and the left side of \eqref{eq:claim} is at most as large as the right side. If $t$ is
even, then the term $f(0)>0$ on the right side was not used in these comparisons, so the inequality is strict. If $t$ is odd, then
the term $f(1)>0$ on the right side was not used, unless $t-2i=1$ for one of the numbers $i$. In this case $1\ge2t-2p+1$, so $t=p$,
and $f(1)$ was compared with $f(2p+1)=f(0)<f(1)$. So the inequality is strict in all cases.

Let $(k,t)\in P$. If $t\ge p$, then the left side of \eqref{eq:claim} is the number of order ideals that contain $(k,t)$, and the
right side is the number of all others. So $(k,t)$ lies in less than half of the order ideals. If $t\le p-1$, let $t'=2p-1-t$, so that
$p\le t'\le2p-1$. The reflection $h\mapsto2p+1-h$ maps the vertices $h>t$ for which $h-t$ is even to the vertices $h\le t'$ for which
$h-t'$ is even. So by (a) the number of order ideals that contain $(k,t)$ is now the right side of \eqref{eq:claim} for $t'$ in place of
$t$, and the number of all others is the left side. Hence $(k,t)$ lies in more than half of the order ideals. \qed

\section{Other heaps}\label{sec:other}

Reiner and Tenner \cite[Definition 3.1]{RT} say that a map $\varphi$ from a finite poset $Q$ onto itself is a \emph{horizontal
folding symmetry} if it reverses the order, $\varphi^2$ is the identity, and there is an order ideal $I$ with $I\cup\varphi(I)=Q$
such that $x\le\varphi(x)$ for all $x\in I$ and no two different elements of $I\cap\varphi(I)$ are comparable. The elements of
$\varphi(I)$ lie \emph{weakly above the fold}, those of $I$ \emph{weakly below the fold}, and those of $I\cap\varphi(I)$ \emph{on the
fold}. The shares of the elements weakly above the fold are at most $\frac12$, with equality only on the fold
\cite[Corollary 3.4]{RT}. Lemma~\ref{lem:direction} extends this to parts of $Q$.

\begin{proposition}\label{prop:other}
Let $Q$ be a finite poset with a horizontal folding symmetry, let $R\subset Q$ contain with every element all larger ones, and let
$x\in Q\setminus R$ lie weakly above the fold of $Q$. Then $\pi_{Q\setminus R}(x)\le\frac12$, and equality is possible only if $x$ lies
on the fold and no element of $R$ is larger than $x$. The same is true if we replace larger by smaller, above by below, and $\le$ by
$\ge$.
\end{proposition}

\begin{proof}
We remove the elements of $R$ one after the other, each time a maximal one among those that are left. It is also maximal in the whole
remaining poset, because all elements larger than an element of $R$ are in $R$. By Lemma~\ref{lem:direction}(a) the share of $x$ never
grows, and it becomes smaller when an element larger than $x$ is removed. At the beginning it is at most $\frac12$, with equality only on
the fold. The last sentence is the first statement for the reversed order.
\end{proof}

So a completion at the top gives the direction of the majority for the pairs that belong to letters weakly above its fold, and a
completion at the bottom for those weakly below its fold. Neither of them says anything about the other side. For example, the heap for
$n=3$ and $p=1$ is a chain $x_1<x_2$, and the shares of $x_1$ and $x_2$ are $\frac23$ and $\frac13$. With three more elements at the top we
get a chain with five elements and the fold at the third one. Both $x_1$ and $x_2$ lie below this fold, but only one of the two shares is
larger than $\frac12$. This is why the proof of Proposition~\ref{prop:heap} needs both completions. The one at the top has its fold at the
height $p$, the one at the bottom has its fold at the height $p-1$, and only together they decide all elements.

The words $(\codd\ceven)^q\codd$ with $q\ge1$ and $2q+2\le n$, followed by some, but not all, of the letters of $\ceven$, are another
example. With the missing letters and a factor $\codd$ at the end, the fold is at the height $q+1$, and every letter on it is smaller than
an added one. With the additional letters once more at the beginning, the fold is at the height $q$. So only pairs that belong to letters of
height $q$ can be ties. For $n\le10$ our second program finds no ties at all.

The question of Reiner and Tenner on the higher Bruhat order $B(n,2)$ \cite[Question 6.1]{RT} stays open: how are the majority relations
of two domains related if the commutation classes differ by one step in which $s_ks_{k+1}s_k$ is replaced by $s_{k+1}s_ks_{k+1}$? Such a
step changes a heap in its interior, and our lemmas only compare heaps that differ at the top or at the bottom.

\section{Programs}

Two programs accompany this paper as ancillary files. They are written in Python, need no other packages, share no code, and run for less
than a minute each. The proofs do not use them. The program \file{verify.py} works directly with the definitions. For $3\le n\le14$ and
$1\le p\le n/2$ it finds all rankings in $D_{n,p}$, counts the votes, and compares the majority relation with $u$. The program
\file{second\_check.py} compares Theorem~\ref{thm:tally} with a direct count for $n\le11$, checks Proposition~\ref{prop:heap} with the
numbers in \eqref{eq:tally} for $n\le60$, and tests the lemmas, Proposition~\ref{prop:other} and the words in Section~\ref{sec:other}.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.


\begin{thebibliography}{99}
\raggedright

\bibitem{AE}
D. Akello-Egwell, C. Leedham-Green, A. Litterick, K. Markstr\"om, and S. Riis, Condorcet domains on at most seven alternatives,
\emph{Math. Social Sci.} \textbf{133} (2025), 23-33. \href{https://arxiv.org/abs/2306.15993}{arXiv:2306.15993}.

\bibitem{DKK}
V. I. Danilov, A. V. Karzanov, and G. Koshevoy, Condorcet domains of tiling type, \emph{Discrete Appl. Math.} \textbf{160} (2012),
933-940. \href{https://arxiv.org/abs/1011.2888}{arXiv:1011.2888}.

\bibitem{Fishburn}
P. Fishburn, Acyclic sets of linear orders, \emph{Soc. Choice Welf.} \textbf{14} (1997), 113-124.
\href{https://doi.org/10.1007/s003550050055}{doi:10.1007/s003550050055}.

\bibitem{FKG}
C. M. Fortuin, P. W. Kasteleyn, and J. Ginibre, Correlation inequalities on some partially ordered sets, \emph{Comm. Math. Phys.}
\textbf{22} (1971), 89-103. \href{https://doi.org/10.1007/BF01651330}{doi:10.1007/BF01651330}.

\bibitem{GR}
\'A. Galambos and V. Reiner, Acyclic sets of linear orders via the Bruhat orders, \emph{Soc. Choice Welf.} \textbf{30} (2008),
245-264. \href{https://doi.org/10.1007/s00355-007-0228-1}{doi:10.1007/s00355-007-0228-1}.

\bibitem{Harris}
T. E. Harris, A lower bound for the critical probability in a certain percolation process, \emph{Proc. Cambridge Philos. Soc.}
\textbf{56} (1960), 13-20. \href{https://doi.org/10.1017/S0305004100034241}{doi:10.1017/S0305004100034241}.

\bibitem{Kleitman}
D. J. Kleitman, Families of non-disjoint subsets, \emph{J. Combin. Theory} \textbf{1} (1966), 153-155.
\href{https://doi.org/10.1016/S0021-9800(66)80012-1}{doi:10.1016/S0021-9800(66)80012-1}.

\bibitem{LL}
J.-P. Labb\'e and C. E. M. C. Lange, Cambrian acyclic domains: counting $c$-singletons, \emph{Order} \textbf{37} (2020), 571-603.
\href{https://arxiv.org/abs/1802.07978}{arXiv:1802.07978}.

\bibitem{PS}
C. Puppe and A. Slinko, Condorcet domains, median graphs and the single-crossing property, \emph{Econom. Theory} \textbf{67} (2019),
285-318. \href{https://arxiv.org/abs/1507.08219}{arXiv:1507.08219}.

\bibitem{RT}
V. Reiner and B. E. Tenner, Majority relations for Condorcet domains of tiling type, preprint, version 1, 23 September 2025.
\href{https://arxiv.org/abs/2509.19614v1}{arXiv:2509.19614v1}.

\end{thebibliography}
\end{document}